\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{cb7dda3eb28125e4c664e8cdf8c3f0c325a82f027357a2203d32ae1be619b19a}

\newcommand{\card}[1]{\##1}
\DeclareMathOperator{\rk}{rank}

\title{Sparse matrices with nonzero diagonal have rank at least $n^2/s$}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Sparse matrices with nonzero diagonal have rank at least $n^2/s$}

\hypersetup{
  pdftitle={Sparse matrices with nonzero diagonal have rank at least n\textasciicircum 2/s},
  pdfauthor={Yifeng Li},
  pdfsubject={Let M be a square matrix over a field K, indexed by a finite set I, with all diagonal entries nonzero, and let s(M) be the number of its nonzero entries. We prove that (\#I)\textasciicircum 2 <= rank(M) s(M), which improves the earlier bound s(M) >= (\#I)\textasciicircum 2/(4 rank(M)) by the factor 4. The statement is proved in Lean 4.},
  pdfkeywords={matrix rank, sparsity, nonzero diagonal, minrank, formal verification}
}

\begin{document}
\maketitle

\begin{abstract}
Let $M$ be a square matrix over a field $K$, indexed by a finite set $I$, with all diagonal
entries nonzero, and let $s(M)$ be the number of its nonzero entries. We prove that
$(\card I)^2\le\rk(M)\,s(M)$, which improves the earlier bound
$s(M)\ge(\card I)^2/(4\rk(M))$ by the factor $4$. The statement is proved in Lean~4.
\end{abstract}


This note registers the theorem of batch \texttt{B0019} of \cite{clarelab2026math}. It bounds the
rank of a square matrix with nonzero diagonal from below by the square of its size divided by the
number of its nonzero entries. The theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

Let $K$ be a field and $I$ a finite set. For a matrix $M\in K^{I\times I}$ let $\rk(M)$ be its
rank and
\[
  s(M)=\card\{(i,j)\in I\times I : M_{ij}\ne0\}
\]
the number of its nonzero entries.

\begin{theorem}[Sparse matrices with nonzero diagonal have rank at least $n^2/s$]\label{thm:main}
Let $K$ be a field, $I$ a finite set and $M\in K^{I\times I}$ a matrix with $M_{ii}\ne0$ for every
$i\in I$. Then
\[
  (\card I)^2\le\rk(M)\,s(M).
\]
\end{theorem}

\section{Earlier work}\label{sec:earlier}

For every $n\times n$ matrix $M$ over a finite field $F$ with $M_{ii}\ne0$ for all $i$,
\cite[Lemma~3, p.~7]{GRWMinrank} proves $s(M)\ge n^2/(4\rk(M))$, where $s(M)$ is the number of
nonzero entries of $M$, and uses it for lower bounds on the minrank of random graphs.
\cite[Lemma~2.5, p.~4]{ABGMMMinrank} restates this bound and remarks that it follows, with a
slightly better constant, from Tur\'an's theorem. New in \cref{thm:main} is the constant $1$ in
place of $4$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proof is in the directory \path{batches/B0019} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0019}{\texttt{\rev}}. The file
\path{batches/B0019/B0019/Statements/Main.lean} states \cref{thm:main} as the proposition
\texttt{B0019.Statements.SparseRankBound}, with $\rk(M)$ as \texttt{Matrix.rank} of Mathlib and
$s(M)$ as the cardinality \texttt{Nat.card} of the subtype of pairs with nonzero entry. The file
\path{batches/B0019/B0019/Verify.lean} proves it as the theorem \texttt{B0019.R0055} and prints its
axioms, which are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The batch is
built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}